\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.11in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Triple-Logarithmic Bound for the Polynomial Szemerédi Theorem},pdfauthor={Sayed Barez}}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{definition}

\allowdisplaybreaks[1]
\title{\LARGE A Triple-Logarithmic Bound for the\\[3pt] Polynomial Szemer\'edi Theorem}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $P_1,\ldots,P_k$ be fixed distinct nonconstant integer polynomials with $P_i(0)=0$. We prove that a subset of $\{1,\ldots,N\}$ containing no configuration $x,x+P_1(y),\ldots,x+P_k(y)$ with distinct entries and a positive integer $y$ has size at most $CN/(\log\log\log N)^c$. The positive constants depend only on the list. The argument permits repeated degrees and linear dependencies. Polynomial differencing over a formal variable makes the final linear shifts share a common direction. A density increment independent of the number of coordinates and a simultaneous recurrence estimate give a tower of height three in the reciprocal density.
\end{abstract}

\section*{Introduction}
The polynomial Szemer\'edi theorem of Bergelson and Leibman \cite{BL} guarantees polynomial
patterns in sets of positive density. Gowers' quantitative question asks for bounds whose
dependence on reciprocal density is a tower of exponentials of fixed height. See Peluse
\cite{Pel} for the formulation and the history of the problem. We give a height that is
independent of the pattern.

\begin{mainthm}\label{thm:main}
Fix distinct nonconstant \(P_1,\dots,P_k\in\mathbb Z[Y]\) with \(P_i(0)=0\). For all sufficiently
large \(N\), every \(A\subseteq\{1,\dots,N\}\) containing no distinct-entry pattern
\[
              x,\quad x+P_1(y),\quad\ldots,\quad x+P_k(y),
              \qquad y\in\mathbb Z_{>0},
\]
satisfies, for constants \(c,C>0\) depending only on the list,
\[
              |A|\le \frac{CN}{(\log\log\log N)^c}.
\]
\end{mainthm}

The list can have repeated degrees, negative leading coefficients and linear dependencies. For
example, the shifts $y,2y,y^2,y^2+y,y^3-7y$ may all be imposed together. For a recent treatment
of the mixed system with shifts $y,2y,y^3$ see Bychawski, G{\l}owacki and Spyrydonov \cite{BGS}.
Restriction of the parameter to a fixed multiple also gives the result for rational polynomials
with zero constant terms after clearing denominators.

Write $\exp_h$ for the $h$-fold exponential. We will show that for $0<\delta\leq1$ and a constant
$C_P$ depending on the list, the bound
\[
                  N\geq \exp_3((C_P/\delta)^{C_P})
\]
suffices to force the configuration at density $\delta$. We use the quantitative inverse theorem
of Leng, Sah and Sawhney \cite[Theorem~1.2]{LSS}. For related polynomial exhaustion techniques
see Kravitz, Kuca and Leng \cite[Section~4]{KKL}.

\paragraph{How the iteration works.}
Suppose a density increment gives a progression of step \(q\). Substituting \(y=qu\) puts every
polynomial shift in \(q\mathbb Z\). But even for \(y^2\), division by the step leaves a
coefficient \(q\) which might exceed the length of the progression.

Use a box whose coordinates multiply powers of a formal variable \(X\). Perform differencing
before evaluating \(X\) at an integer. For each resulting linear coefficient \(A_i(X)\) other
than the distinguished \(A_*\), put \(C_i=A_*-A_i\). Then \(B=X\prod_{i\ne *}C_i\ne0\). Changing
\(y\) by \((B/C_i)u\) and \(x\) by \(-A_i(B/C_i)u\) fixes factor \(i\) and shifts the
distinguished factor by \emph{the same \(Bu\)} every time.

Cauchy--Schwarz produces a cube in these common directions. A single copy of the interval inverse
theorem could lose too much in the rank. Instead we accumulate tests until their conditional mean
captures a fixed fraction of the original cube statistic. Partition for all tests at once, using
steps \(t,t^2,\ldots\) along \(1,B,\ldots\). After multiplication by \(B\), the steps are exactly
powers of a new radix \(tB\). This restores the original form of the question with fewer
coordinates and higher density. The gain is independent of the number of coordinates.

Sections~\ref{sec:i1}--\ref{sec:i5} give an elementary bound, allowing a height that depends on
the pattern. Sections~\ref{sec:j6}--\ref{sec:j8} replace the approximation estimate and count the
exponentials. The appendix records details about the interval normalization, centered factor and gain.
Call a function of parameters elementary if bounded above by a tower of fixed height with a
polynomial at the bottom, evaluated on those parameters plus 2. All constants and heights may
depend on the original polynomial list. Write \(I_L=\{0,\ldots,L-1\}\). We always let side
lengths be integers, rounding upward for requirements and downward for restrictions. The sign
issue in orienting positive parameters is addressed in Section~\ref{sec:i5}.

\section{Weighted subdivisions}\label{sec:i1}

We first record explicit dependence in a simultaneous approximation fact. For \(m\) real numbers
\(\theta_i\), exponents \(1\le r_i\le R\) and \(0<\epsilon<1/2\), there is a positive
\(t\le(2/\epsilon)^{E(m,R)}\) such that
\[
 \|\theta_i t^{r_i}\|_{\mathbb R/\mathbb Z}\le\epsilon\quad(1\le i\le m),
\]
where \(E\) is elementary. Only the exponent of \(1/\epsilon\) matters.

Here are details to keep the dependence uniform in degree. For one exponent \(r=1\) use
Dirichlet. For \(r\ge2\) take \(L\) large and a reduced Dirichlet approximation \(a/q\) to
\(\theta\) with \(q\le L^{r-1/2}\) and \(|q\theta-a|\le 2L^{-r+1/2}\). If \(q\le L^{1/2}\) then
\(\|\theta q^r\|\le2L^{-r/2}\). Otherwise for every positive integer \(j\), putting \(b=r!j\), we have
\[
 |\mathbb E_{1\le n\le L} e(j\theta n^r)|^{2^{r-1}}
 \le C_r(1+b)L^{-1/8},\qquad e(w)=\exp(2\pi i w),
\]
with elementary \(C_r\). Indeed differencing \(r-1\) times gives at most
\[
 4^{2^r}\left( r/L+L^{-r}\sum_{1\le u_1,\ldots,u_{r-1}\le L}
 \min(L,\|b\theta u_1\cdots u_{r-1}\|^{-1})\right).
\]
At each stage expand the square of the sum on the remaining interval by differences \(|u|<L\),
using Cauchy--Schwarz on the previous increments. Each normalized step costs at most a factor 2
before squaring again, zero increments contribute \(O(r/L)\) inside the displayed allowance, and
the last sum is geometric. For \(s=r-1\) the ordered factorization count is \(\le D_r
n^{1/(4r)}\) with \(D_r\) elementary. For primes \(p\ge s^{4r}\) use \(\binom{a+s-1}{s-1}\le
s^a\). For smaller primes bound the local ratio by \((1-2^{-1/(4r)})^{-s}\) using the generating
series. In a block of \(q\) consecutive products \(n\) viewed as integers, \(b\theta n\) is
within \(2b/q\) of a fixed translate of \(ban/q\). Each arc of length \(1/q\) therefore receives
\(O(1+b)\) points, as the exact grid has spacing \(\gcd(b,q)/q\) and multiplicity \(\gcd(b,q)\).
Summing the geometric bound over the block costs \(O((1+b)(L+q\log(2q)))\). Multiplying by
\(D_rL^{1/4}(1+L^{r-1}/q)L^{-r}\) gives the assertion. If all distances for \(1\le n\le L\)
exceed \(\epsilon\), the Fejér kernel of order \(J=\lceil4/\epsilon^2\rceil\) has average at most
\(1/4\) there. Its constant coefficient is one and the other coefficients have modulus at most
one, so some \(j\le J\) has exponential average of modulus at least \(1/(4J)\). The last estimate
rules this out for \(L=\lceil(2/\epsilon)^{E_0(R)}\rceil\) with elementary \(E_0\).

For the simultaneous statement choose factors \(t_i\) of \(t\) successively. Set their bounds
backwards as \(B_i=(2\prod_{j>i}B_j^R/\epsilon)^{E_0(R)}\) with the exponent enlarged for
rounding. At step \(i\) apply the single estimate to \(\theta_i(\prod_{j<i}t_j)^{r_i}\) with
tolerance \(\epsilon/\prod_{j>i}B_j^R\). The total exponent is at most \((1+R E_0(R))^m\).

\begin{lem}[Weighted subdivision]\label{lem:slice}
Let \(v_1,\ldots,v_l\) be independent integer vectors in \(\mathbb Z^m\) with entries bounded by
\(V\ge1\). On \(I_L^m\) take \(J\) functions of the form \(F(g(a+\lambda\cdot z)\Gamma)\) with
arbitrary integer \(a,\lambda\), polynomial \(g\) on a filtered nilmanifold of degree at most a
fixed \(s\), and dimension, complexity and Lipschitz norm at most \(U\) as in the cited inverse
theorem. For \(0<\zeta<1/2\) one can partition all except a proportion \(\zeta\) of the box into sets
\[
 z_0+\sum_{j=1}^{l} t^j v_j I_H,\qquad t\in\mathbb N,
 \tag{1}\label{eq:i1}
\]
with oscillation at most \(\zeta\) for every test on each set, provided \(H\ge2\) and
\[
 L\ge H^{E_*},\quad E_*\text{ elementary in }m,l,V,J,U,\zeta^{-1}.
\]
The integer \(t\) can vary between parts.

\end{lem}
\begin{proof}
To begin, partition into such slices with \(t=1\) of a large intermediate side \(S\). In each
coset of the lattice generated by the \(v_j\) use translates of the standard side \(S\) grid in
those coordinates. Discard incomplete pieces. Any point discarded is within \(lVS\) of the
ambient boundary, costing at most \(2mlVS/L\). We now work in coordinates on a full \(l\)-box.

For each nilsequence take second-kind Mal'cev coordinates arranged by filtration weight, using
\cite[Definitions~3.1 and~3.3--3.5]{LSS}. These give precisely integral second-kind coordinates
for the lattice, structure constants of height at most the complexity, and a Lipschitz norm
including the supremum. Coordinates are real polynomials in the \(l\) variables of degree bounded
in terms of \(s\) alone, with unrestricted coefficients. This follows from the filtered Taylor
expansion \(g(n)=\prod_{i=0}^s g_i^{\binom ni}\) and the finite Baker--Campbell--Hausdorff
formula. Right multiplication by a lattice element adds its integral coordinates to each block,
plus polynomials in strictly lower blocks of the two factors, of degree bounded in terms of
\(s\). These facts follow also by passage to first-kind coordinates where brackets raise weight
and then by triangular inversion. The quotient metric distance between two points represented in
\([-2,2]^{\dim G}\) is at most an elementary function of \(U\) times the maximum coordinate
difference. Indeed the coordinate law for \(ab^{-1}\) there has derivatives bounded by such a
function, since the bracket depth is bounded, each structure coefficient is bounded by \(U\), and
there are at most polynomially many indices for fixed \(s\). Apply the defining right-invariant
metric upper bound and project. Thus it suffices to make each block, after right lattice
translations, stay within \(\rho\) of a fixed vector in \([0,1)^{\dim (G_i/G_{i+1})}\), where
\(\rho^{-1}\) is elementary in \(U,\zeta^{-1}\).

Process weights from low to high. All coordinates still to be treated are polynomials of degree
bounded solely by \(s\), since at each of at most \(s\) stages we use affine substitutions and
the coordinate law with polynomial integral corrections of bounded degree. At a block, handle all
tests simultaneously. First subdivide for the top ordinary total degree \(d\) of its polynomials,
then for \(d-1,\ldots,1\). At the step for degree \(a'\), use subboxes \(z=b+(t^j w_j)_j\) of
side \(S'\). The top homogeneous coefficient \(\theta_\nu\) of the as-yet untreated polynomial
becomes \(\theta_\nu t^{\sum_j j\nu_j}\), independently of \(b\). Choose \(t\) by the
simultaneous lemma making these coefficients integral up to \(\rho/(d(1+l)^d (S')^d)\), for all
tests and coordinates in this block. If \(d=0\) no such step is needed. The error polynomial is
uniformly bounded by \(\rho/d\) on the subbox. Remove the integral polynomial by right
multiplication with negative integral coordinates in this block only. Retain the small error,
without acting on it again. Subsequent subdivisions merely restrict the error functions, and the
full polynomial expressions are retained for higher blocks. Handle the constant by an integral
translation to \([0,1)\). No previously treated block is changed.

Each subdivision uses the grid in each residue class modulo \((t^j)_j\), losing at most \(2l t^l
S'/S_{\rm old}\) of that stage's domain. The integer \(t\) is chosen before the origins and is
bounded by \((S')^{E'}\) with elementary \(E'\) in the stated parameters. Thus all intermediate
sizes can be set backwards as fixed powers of the desired next size, with elementary exponents,
allocating equal shares of \(\zeta\) to the discards. There are boundedly many stages depending
on \(s\) alone. Composing diagonal dilations multiplies the \(t\)'s. This proves \eqref{eq:i1}.
\end{proof}

\section{A rank-independent increment from local cubes}\label{sec:i2}

\begin{lem}\label{lem:cubes}
For real \(f\) supported on \(I_L^m\), write
\[
 Q_s(f)=\mathbb E_{z\in I_L^m}\mathbb E_{u_i,u'_i\in I_M^m}
 \prod_{\omega\in\{0,1\}^s} f\left(z+\sum_i\omega_i(u_i-u'_i)\right).
\]
Values off the box are zero. Suppose \(s\ge2,\ M\le L\le W M,\ |f|\le1,\ Q_s(f)\ge\eta>0\). Then
there is a test of the form in Section~\ref{sec:i1} with
\[
 |\mathbb E_{z\in I_L^m} f(z)F(g(a+\lambda\cdot z)\Gamma)|\ge\gamma ,
\]
where the complexity, dimension, Lipschitz norm and \(\gamma^{-1}\) have an elementary bound in
\(m,W,\eta^{-1}\), for fixed \(s\).

\end{lem}
\begin{proof}
Encode by \(e(z)=\sum_{i=1}^m z_i J^{i-1}\), \(J=(4s+4)L\), and put \(T=J^m\). Use zero extension
on \(I_T\) and then a cyclic group of order \(p=(4s+4)T\). For the cube with increments
\(e(u_i)-e(u'_i)\), every argument landing in the encoded support comes from the corresponding
actual integer vector, by the bounds on \(J,p\) and reduction modulo \(J\) one digit at a time.
The probability density of one increment relative to uniform measure has nonnegative Fourier
coefficients and Fourier \(\ell^1\) norm \(p/M^m\) by evaluation at zero. Expand all such
densities. Each resulting cube average is bounded by \(\|\tilde f\|_{U^s(\mathbb Z/p)}^{2^s}\),
by putting the characters on the singleton and base vertices and applying
Gowers--Cauchy--Schwarz. Linear modulation preserves these norms for \(s\ge2\). Hence
\[
 \eta L^m/p\le(p/M^m)^s\|\tilde f\|_{U^s(\mathbb Z/p)}^{2^s}.
\]
The normalized \(U^s[I_T]\) is at least as large, by the definition using zero extension and
division by the interval indicator norm. All ratios are bounded by powers of \(4(s+1)W\) with
exponent \(O_s(m)\). Apply \cite[Theorem~1.2]{LSS} after shifting the interval by one, and pull
back to the encoded support. This proves the claim. The supremum norm of the test can be included
in the bound, or one may subtract a fixed value if testing a mean-zero residual and use the
diameter bound from the Mal'cev coordinates.

\end{proof}

\begin{prop}\label{prop:gain}
Use the directions $v_j$ and entry bound $V$ of Lemma~\ref{lem:slice} and the parameters
$s,M,L,W$ of Lemma~\ref{lem:cubes}. Let \(A_0\subset I_L^m\) have density \(\beta\) and let \(f=1_{A_0}-\alpha\) on this box for
any \(0\le\alpha\le1\). Suppose
\[
 Q_s(f)\ge\eta,\qquad |\beta-\alpha|\le b/10,\qquad b=\eta/2^{s+2}.
\]
Then some box \eqref{eq:i1} has density at least \(\alpha+b/4\) for \(A_0\), provided \(L\ge
H^{E_{**}}\) with exponent elementary in \(m,l,V,W,\eta^{-1}\) for fixed \(s\).

\end{prop}
\begin{proof}
Begin with the trivial partition \(\mathcal P\) and set \(h=\mathbb E(f\mid\mathcal P)\). While
\(Q_s(f-h)\ge\eta/2\), apply the preceding inverse step to the residual, whose modulus is at most
one. Use the real or imaginary part with absolute correlation at least \(\gamma/2\), and
partition that test into bins of width \(\gamma/8\) with an arbitrary common offset. The binned
test still has correlation at least \(\gamma/4\). If the uniform bound for the tests is
\(U\ge1\), the squared \(L^2\) energy of the conditional mean increases by at least
\((\gamma/(8U))^2\) by orthogonality and Cauchy--Schwarz. Hence there are at most
\(J_0=1+\lceil(8U/\gamma)^2\rceil\) tests. Choose each offset when adding it so that the fraction
within distance \(\zeta\) of any bin edge is at most \(16\zeta/\gamma\) by averaging offsets,
where \(\zeta=b\gamma/(10^4 J_0)\) and \(\gamma\le1\).

At termination telescoping the cube product shows
\[
 \eta/2\le 2^s\mathbb E|h|.
\]
In fact every vertex, on restricting to the original box, has mass at most its uniform mass. Thus
\(\mathbb E h_+\ge b-b/20\). Apply Section~\ref{sec:i1} to the final list with tolerance
\(\zeta\). All but at most \(\zeta+16J_0\zeta/\gamma\) of the points lie in full pieces contained
in one atom of \(\mathcal P\), since a piece crossing a bin edge lies within \(\zeta\) of that
edge in the relevant test. On the union of atoms where \(h>0\), the sum of \(f\) divided by the
whole box size equals \(\mathbb E h_+\). Deleting the exceptional points leaves at least \(b/2\)
in this normalization. One full piece therefore has the claimed density. In particular, the many
inverse calls affect the eventual size requirement only through a simultaneous list and an
elementary tolerance.
\end{proof}

\section{Polynomial differencing in a formal variable}\label{sec:i3}

Write $D=\max_i\deg P_i$ and set $P_0=0$. Put \(\mathcal V_R=X\mathbb Z[X]_{\le R-1}\),
identified with \(\mathbb Z^R\). We use \(Y\) as the pattern variable. Let \(\mathcal A\subset
I_N^R\) have density \(\alpha\ge\delta\) and suppose that
\[
 x,\ x+P_1(y),\ldots,x+P_k(y)\in\mathcal A
 \tag{2}\label{eq:i2}
\]
never occurs for any \(y\in\mathcal V_J\) with coefficients in \([1,K]\), where \(J=\lfloor
R/D\rfloor\) and \(K=\lfloor N^{1/(2D)}\rfloor\). Here \(N\) is a side length. It will suffice
that \(N\) exceed an elementary bound in \(R,\delta^{-1}\).

\begin{prop}\label{prop:pet}
Under the preceding hypotheses there are integers \(1\le s\le s_0\), a nonzero \(B(X)\in X\mathbb
Z[X]\) of degree at most \(a_0\) and coefficient sum norm at most \(U_0\), and \(m=J-a_0\), such
that for \(f=1_{\mathcal A}-\alpha\) on the ambient box, extended by zero,
\[
 \mathbb E_{x\in I_N^R}\mathbb E_{u_i,u'_i\in I_M^m}
 \prod_{\omega\in\{0,1\}^s} f\left(x+B(X)\sum_i\omega_i(u_i-u'_i)\right)
 \ge \eta .
 \tag{3}\label{eq:i3}
\]
In \eqref{eq:i3} coefficient vectors \(u\) represent \(\sum_{r=0}^{m-1}u_{r+1}X^r\), \(M=\lfloor
K^{1/2}\rfloor\), the constants \(s_0,a_0\) depend only on the original list, and
\(U_0,\eta^{-1}\le(C/\delta)^C\) are independent of \(R\). Take \(R\) large enough that
\(m\ge1\). We may take \(s\ge2\) by Cauchy--Schwarz, as explained below.

\end{prop}
\begin{proof}
The shifts \(P_i(y)\) have coefficient size at most \(C(JK)^D\), so all but \(O(R(JK)^D/N)\) of
base points stay inside the box, uniformly in \(y\). Expand the zero average in \eqref{eq:i2} by
telescoping between \(1_{\mathcal A}\) and \(\alpha\) times the box indicator. Some resulting
average has absolute value at least \(\delta^{k+1}/(2(k+1))\), with one designated factor
\(f(x+P_*(y))\), allowing \(P_*=0\), and all others bounded by one.

For precision, we give the differencing procedure. Starting from a family of distinct polynomials
up to constants, translate \(x\) by a member whose difference from the designated member has
maximal degree, making the designated polynomial have highest degree. This works by the triangle
inequality for degree. Absorb constant offsets into the functions. The following operation on the
family of nonconstant polynomials \(Q\) uses a pivot \(P\) of least degree. It replaces the list by
\[
 Q(Y)-P(Y),\qquad Q(Y+hX)-P(Y)
 \tag{4}\label{eq:i4}
\]
for each nonconstant old member. Absorb the constant terms of the resulting polynomials into
their functions and multiply factors coinciding modulo constants. In detail we perform the
following steps.

\begin{itemize}
\item With a constant member present multiply all constant factors into one and remove it by
averaging shifts in the parameter and applying Cauchy--Schwarz in \((x,y)\), differencing \(y\)
by \(hX\). This gives the family \(Q(Y),Q(Y+hX)\) for nonconstant \(Q\). Translate \(x\) to
subtract the pivot \(P(Y)\). The resulting nonconstant list is \eqref{eq:i4} for the
\emph{nonconstant} old members only, together with a possible new constant factor.
\item If there is no constant member, use the same procedure with constant function one.
\end{itemize}

For this step the designated member \(Q_*\) has highest degree \(d>1\). If the pivot has smaller
degree, keep the unshifted designated member of \eqref{eq:i4}. If all members have degree \(d\)
with different leading coefficients occurring, choose a pivot of leading coefficient different
from the designated one and again keep the unshifted member. If all members have degree \(d\) and
their leading coefficients agree, choose any pivot other than the designated one if available. In
this last case all differences have degree at most \(d-1\), and we \emph{keep the shifted
designated member}. Its degree is exactly \(d-1\) except for at most one \(h\), by the
coefficient of \(Y^{d-1}\). The same rule works for a singleton list. In every case the
designated member is isolated modulo constants for all but boundedly many \(h\). Indeed among the
same branch this follows from old distinctness. Across branches an equality of derivatives
involving the designated polynomial holds for at most one \(h\) per member, by its degree and the
fact that \(\mathbb Z[X]\) has characteristic zero and is an integral domain. Hence the
designated function remains \(f\) up to translation.

The vector of counts of distinct leading coefficients at each degree, highest degree first,
decreases lexicographically. Above the pivot degree the counts are unchanged, and at that degree
translation removes one class. The number of members at most doubles. Thus there is a bound on
the number of steps depending on the initial degrees and length only, by well-foundedness and
finite branching of the possible count and size lists. At termination we have a designated linear
member and distinct linear coefficients, possibly also zero. The degrees in \(X\) and coefficient
norms of all new polynomials are bounded solely in terms of the list and the maximum \(|h|\),
with polynomial dependence for the norms. All intermediate \(x\)-shifts expressed in terms of the
original polynomials at \(y+cX\) have degree at most \(R\) in \(X\), since they are sums and
differences of the original values. Their sizes are \(O((J(K+O(\max |h|)))^D)\).

\smallskip\noindent\emph{Quantitative control of differencing.}
We justify \eqref{eq:i4}. For any current average of modulus \(\lambda>0\) choose \(H_0=\lceil
C_0/\lambda^2\rceil\) with \(C_0\) larger than 100 times the bound on the number of excluded
\(h\)'s. Average translations \(y\mapsto y+aX\) with \(1\le a\le H_0\), costing \(O(H_0/K)\).
Apply Cauchy--Schwarz in the pair \((x,y)\) to remove the constant function, expanding the square
over \(a,a'\) and recentering by \(a'X\). The cost of recentering is again \(O(H_0/K)\). The law
of \(h=a-a'\) has point masses at most \(1/H_0\). Thus an allowed \(h\) leaves modulus at least
\(\lambda^2/4\) for large enough \(K\), including the cost of translating \(x\) to subtract the
pivot. Throughout, the cost of translating uniform \(x\) by a possibly \(y\)-dependent shift
bounded by \(S\) in each coordinate is at most \(2RS/N\) for a bounded integrand, by symmetric
difference. Translated functions are defined on the full lattice. In particular all translation
errors tend to zero with the asserted elementary size threshold. The number of applications is
fixed, so all inverse lower bounds and shifts \(H_0\) are polynomial in \(\delta^{-1}\).

\smallskip\noindent\emph{A common multiple.}
Write \(A_*(X)Y\) for the designated linear term, with other terms \(A_i(X)Y\). Include \(A_i=0\)
even if absent, using a dummy factor one. Let
\[
 C_i=A_*-A_i,\qquad B=X\prod_i C_i.
\]
All \(C_i\) are nonzero. Enlarge \(a_0\) once and for all to bound the degree of \(B\). To remove
factor \(i\), translate
\[
 y\longmapsto y+(B/C_i)u,\qquad
 x\longmapsto x-A_i(B/C_i)u
\]
with \(u\) uniform as in \eqref{eq:i3}. The \(y\)-shift belongs to \(\mathcal V_J\) and the
\(x\)-shift belongs to \(\mathcal V_R\). For the latter degree bound, each linear coefficient
\(A_i\) has \(X\)-degree \(\le D-1\) since each substitution \(Y\mapsto Y+hX\) preserves the
bound \(D\) for total degree in \(X,Y\), which gives \(J+D-1\le R\) for \(J\ge1\). The cost in
total variation is at most \(O(J U_1 M/K+R U_1 M/N)\), \(U_1\) polynomial in \(\delta^{-1}\).
Factor \(i\), including every copy from previous operations, is unchanged. Remove it by
Cauchy--Schwarz over all variables except the new \(u\), introducing an independent \(u'\). Each
remaining factor now occurs in two copies with this increment. The designated member always
acquires offsets \(Bu,Bu'\). At the end translate \(x\) by the common base offset including the
term \(A_*y\) and the previously absorbed constant. This gives exactly \eqref{eq:i3}, with an
error covered by the same translation bounds. If there is only one direction, append a dummy
Cauchy--Schwarz step translating \(x\) by \(Bu\) for an independent \(u\), squaring the bound and
recentering. Every application uses an absolute-value lower bound until the final squared
average, which is nonnegative before recentering. This establishes \eqref{eq:i3}.
\end{proof}

\section{Changing to the next powers}\label{sec:i4}

Use Proposition~\ref{prop:pet}. Let \(b_0=\eta/2^{s_0+4}\). Choose \(L=\lceil W M\rceil\) with
\(W=\lceil100(s_0+1)m/\eta\rceil\). For uniform \(x\in I_N^R\) consider the chart
\[
 z\in I_L^m\longmapsto x+B(X)z .
\]
Discard origins for which any such point falls outside the old box, costing at most \(2RU_0
L/N\). The map is injective. On good charts let \(\beta_x\) be the density. Then the average of
\(\beta_x\) differs from \(\alpha\) by at most \(O(RU_0 L/N)\), by translation. The average local
cube value \(Q_s\) of the centered restriction \(1_{\mathcal A}(x+Bz)-\alpha\), zero-extended
from each chart, is at least \(\eta/2\) for large enough \(N\). Indeed insert the independent
shift \(Bz\) of the base in \eqref{eq:i3}, then discard cubes leaving \(I_L^m\) at cost at most
\(2s_0m M/L\) and discard the bad origins.

There is either a chart of density \(\alpha+c_0\) or greater, or a chart with cube value at least
\(\eta/4\) and \(|\beta_x-\alpha|\le b_0/10\), for \(c_0=\eta b_0/1000\). Otherwise the
proportion with low density, \(\beta_x<\alpha-b_0/10\), is at most \(20c_0/b_0\) by the mean
estimate with error at most \(c_0\), incompatible with the lower bound for the cube average. In
the second case apply Proposition~\ref{prop:gain} with \(\eta/4\) in place of \(\eta\). In the
first use the simple lattice slicing in Section~\ref{sec:i1} with a discarded fraction at most
\(c_0/4\). In both cases take
\[
 l=\lfloor m/a_0\rfloor,\qquad v_j=B^{j-1}\quad(1\le j\le l).
\]
Their degrees are \(<m\), they are independent since \(B\) is nonconstant, and their coefficient
norms are at most \((1+U_0)^l\). This yields, whenever \(l\ge1\), a new chart
\[
 (w_1,\ldots,w_l)\in I_H^l\longmapsto x_0+\sum_{j=1}^l(tB(X))^j w_j
 \tag{5}\label{eq:i5}
\]
inside the old box, on which the density is at least \(\alpha+c_0/2\). It is enough that \(N\ge
H^{E(R,\delta^{-1})}\) for an elementary \(E\) independent of \(H\ge2\), since \(L\ge
N^{1/(5D)}\) for large \(N\), and all lower thresholds in Section~\ref{sec:i3} and this section
can also be absorbed in the exponent. In particular there is a gain \(\kappa=(\delta/C)^C\)
independent of \(R\), decreasing it if necessary.

\section{Initialization, sign and iteration}\label{sec:i5}

We first prove the fixed-height version of Theorem~\ref{thm:main}. The common radix at a given
step may be negative. Choose an integer \(T_0\ge1\) larger than the absolute values of all
integer roots of all nonzero differences \(P_i-P_j\), including \(P_0=0\). Work with integer boxes
\[
 z\in I_N^R\longmapsto b+\sum_{j=1}^R q^j z_j,\qquad q\in\mathbb Z ,
\]
mapping injectively into the original interval. If \(R\ge2\) then \(|q|\ge N\), since otherwise
\(q\cdot q-q^2=0\) gives a collision, or \(q=0\) gives one directly. The variable \(y\) in
\eqref{eq:i2} evaluates at \(q\) to a number of sign \(\operatorname{sgn}(q)^J\) and magnitude at
least \(|q|>T_0\), since all coefficients are positive and at most \(K<|q|\), the leading term
dominates, and the value is divisible by \(q\). Use the list \(P_i(\operatorname{sgn}(q)^J Y)\)
in Sections~\ref{sec:i3}--\ref{sec:i4}. The constants can be chosen for both possible lists. In
the absence of a desired pattern in the original set, \eqref{eq:i2} is then impossible. The new
chart \eqref{eq:i5} after evaluation is again of the required form with radix \(tB(q)\) and is
injective by composition. Radices can change sign without loss.

Let the original density be at least \(\delta\). Use \(\delta/2\) in the lower bounds and take
\(n=\lceil2/\kappa\rceil\) iterations. The update \(R\mapsto\lfloor(\lfloor
R/D\rfloor-a_0)/a_0\rfloor\) leaves at least two coordinates after \(n\) steps if we start for
example at \(R_0=(10D(a_0+1))^{n+1}\). All rank and size parameters apart from the side lengths
are bounded elementarily in \(\delta^{-1}\). Take one common upper bound \(E\ge2\) for the
exponents in Section~\ref{sec:i4} for these ranks, elementary in \(\delta^{-1}\). Start with the
side length \(N_0= (T_0+10)^{\lceil E\rceil^n}\), using successively the predetermined integral
sides \((T_0+10)^{\lceil E\rceil^{n-j}}\) after \(j\) steps. This is still elementary, since
iteration multiplies exponents.

For the initial embedding in an interval of size \(N_{\rm orig}\) take \(q=2N_0\) and a uniformly
translated power box in that interval. The span \(S\le R_0 N_0(2N_0)^{R_0}\) is independent of
\(N_{\rm orig}\). For \(N_{\rm orig}\ge 10(S+1)/\delta\), averaging the origin uniformly over the
first \(N_{\rm orig}-S\) integers gives a box with density at least \(\delta/2\), by deleting at
most \(S\) terms for each coordinate vector. Injectivity follows by base expansion. The
successive density gains force a density above one. This proves the fixed-height assertion.

The stronger simultaneous estimate in Section~\ref{sec:j7} gives height three for every pattern. The rank can be exponential in a power of
\(1/\delta\). The energy step can require exponentially many tests even in that rank. To save a
logarithm each new relation cuts a rational subspace by one dimension with all normals from the
same frequency box. Compare Lyall and Rice \cite{LR} and Maynard \cite{Maynard}. We need control
as the degree grows.

\section{A Weyl estimate with explicit degree dependence}\label{sec:j6}

\begin{lem}\label{lem:weyl}
Write \(e(t)=\exp(2\pi i t)\). If \(r,L\ge2\), \(|\theta-a/q|\le q^{-2}\) in reduced form and
\(1\le q\le L^r\), then
\[
 \left|\mathbb E_{1\le n\le L} e(\theta n^r)\right|^{2^r}
 \le C_r (1+\log L)^{C(r+1)^2}
       (L^{-1}+q^{-1}+q L^{-r}),\qquad
 \log C_r\le 2^{C(r+1)}.                                      \tag{6}\label{eq:j1}
\]
Here \(C\) is an absolute constant that may increase.
\end{lem}
\begin{proof}
Use \(r-1\) differences as in Section~\ref{sec:i1}. Apart from a factor \(4^{2^r}\) and a term
\(r/L\), the \(2^{r-1}\)-st power is bounded by
\[
 L^{-r}\sum_{n\le L^{r-1}} d_{r-1}(n)\min(L,\|r!\theta n\|^{-1}),
\]
where \(d_j\) counts ordered positive factorizations.
For \(X=L^{r-1}\),
\(\sum_{n\le X}d_j(n)^2\le X(1+\log X)^{j^2-1}\).
Indeed \(d_j^2\le d_{j^2}\) by realizing pairs of exponent compositions as row and column sums of
a nonnegative integer matrix at each prime. Sum over the last factor first. In a block of \(q\)
terms the points \(r!\theta n\) are within \(r!/q\) of a translate of the rational grid. Each arc
of length \(1/q\) receives \(O(1+r!)\) points including multiplicity. The sum of minima is
\(\ll(1+r!)(1+X/q)(L+q\log(2q))\). Bound their squares by \(L\) times the minima. Cauchy--Schwarz
gives \eqref{eq:j1}.
\end{proof}

\section{Simultaneous recurrence for one exponent}\label{sec:j7}

\begin{lem}\label{lem:rec}
For \(d,r\ge1\), \(0<\epsilon<1/2\) and \(\alpha\in\mathbb R^d\), we claim
\[
 \exists\,1\le n\le (2d/\epsilon)^{2^{C(r+1)}(d+1)^C}
 \quad\text{with}\quad
 \mathrm{dist}_2(n^r\alpha,\mathbb Z^d)\le\epsilon .              \tag{7}\label{eq:j2}
\]
\end{lem}
\begin{proof}
For \(r=1\) use Dirichlet with tolerance \(\epsilon/\sqrt d\). For \(r\ge2\) set
\(H=\lceil(100d/\epsilon)^4\rceil\). Use the product in \(d\) coordinates of the \(2d\)-th power
of \(K_H(t)=|H^{-1}\sum_{j=1}^H e(jt)|^2\). This product has nonnegative Fourier coefficients of
sum one and frequencies \(\|h\|_\infty\le 2dH\). Its constant coefficient is at least
\(\mu=(4dH+1)^{-d}\) since no coefficient exceeds the constant one.
Beyond distance \(\epsilon/2\) the product is at most \((d/(H^2\epsilon^2))^{2d}\le\mu/2\) by one
coordinate. For initial length \(Y\) put
\[
 B=\left\lceil 100 C_r(2/\mu)^{2^r}(1+\log Y)^{C(r+1)^2} \right\rceil,\quad D=(10dH)^{2d}.
\]
Start with \(W=\mathbb R^d,\ \beta=\alpha,\ L=Y\). At each stage \(W\) is cut out by independent
old frequencies, \(\beta\in W\), and \(10B\le L\le Y\). If no \(1\le n\le L\) gives distance at
most \(\epsilon/2\) for \(n^r\beta\), averaging the product supplies a frequency \(h\) nonzero on
\(W\) with \(|\mathbb E_{n\le L}e(n^r h\cdot\beta)|\ge\mu/2\). Indeed orthogonal frequencies
contribute nonnegatively including the constant. Apply Dirichlet up to denominator \(\lfloor
L^r/B\rfloor\). By Lemma~\ref{lem:weyl} the reduced fraction has \(q\le B\) and \(|q
h\cdot\beta-a|\le2B L^{-r}\).

Let \(\xi\) be the projection of \(h\) on \(W\). The ratio of volumes of the augmented and old
parallelepipeds of normals is \(\|\xi\|_2\ge 1/D\) by integral minors and Hadamard. There is
\(v\in W\cap\mathbb Z^d\) with \(1\le h\cdot v=m\le D\). Take signed cofactors of the old rows on
columns of a nonzero augmented maximal minor, extending by zero and choosing sign.

Set \(u=qm,\ W'=W\cap h^\perp\). Project
\(u^r\beta-(u^r a/(qm))v\)
orthogonally to \(W'\) to obtain \(\beta'\). The subtracted vector is integral. The projection
changes this difference by at most \(2DBu^r L^{-r}\). For
\[
 A=100d(DB)^2/\epsilon,\qquad L'=\lfloor L/A\rfloor,
\]
each \(n'\le L'\) has \(un'\le L\), and the torus distance between \((un')^r\beta\) and
\(n'^r\beta'\) is at most \(\epsilon/(2d)\). Recurse. At most \(d\) cuts are possible and the
zero space gives an immediate hit. Lifting back gives total error at most \(\epsilon\).

It suffices that \(Y\ge10B(2A)^d\). The logarithm of the right side is at most
\[
 K\big(\log(2d/\epsilon)+\log(1+\log Y)\big),\qquad
 K=2^{C(r+1)}(d+1)^C .
\]
Taking \(\log Y\) about \(100K^2\log(2d/\epsilon)\) suffices by \(\log(1+x)\le 2\sqrt{x}\).
Enlarging \(C\) absorbs rounding. This proves \eqref{eq:j2}.
\end{proof}

For \(d\) coordinates with possibly different exponents between \(1\) and \(R\), group them by
equal exponent. Apply Lemma~\ref{lem:rec} once per nonempty group in increasing order to the
coefficients already multiplied by the corresponding powers of the previous factors. Set factor
bounds backwards as in Section~\ref{sec:i1} with tolerance \(\epsilon\) divided by the product of
all later bounds raised to \(R\). Thus a single integer \(t\) works, with
\[
 t\le(2d/\epsilon)^{E},\qquad E\le
 (2+2R\,2^{C(R+1)}(d+1)^C)^R.                              \tag{8}\label{eq:j3}
\]
Indeed on the logarithmic scale each backward step multiplies one plus \(R\) times the cumulative
exponent by at most the parenthesized factor. In particular \(\log E\ll R(R+\log(2d))\).

\section{The height of the bound}\label{sec:j8}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the list. Set \(Z=2+R+\delta^{-1}\) for current rank \(R\) and density lower bound
\(\delta\). Here ``polynomial'' means \(Z^{O_P(1)}\) up to list-dependent constants. Cube orders
\(s\) and ordinary coordinate degrees of the subdivisions are bounded in terms of the list alone.
Degree \emph{in the dilation} can grow linearly in \(R\).

\begin{itemize}
\item In Sections~\ref{sec:i3}--\ref{sec:i4}, \(m,l,W,\eta^{-1},U_0,b_0^{-1},c_0^{-1}\) are
polynomial, and \(\log(2V)\) is polynomial since \(V\le(1+U_0)^l\). Differencing needs only a
polynomial lower bound on the side. The translation losses are polynomial factors times negative
fixed powers of the side.
\item In Section~\ref{sec:i2} the encoding loses at most \((p_*/L^m)(p_*/M^m)^s\) in the powered
norm for the auxiliary cyclic order \(p_*\). Its logarithm is polynomial. With threshold
\(\eta/2\) the logarithm of the reciprocal inverse-theorem input is polynomial. By
Leng--Sah--Sawhney the dimension is polynomial and the logarithms of complexity, Lipschitz bound
and reciprocal correlation are polynomial. This holds for every residual since its absolute value
is at most one. Bound the test itself by the Lipschitz norm or subtract a constant on a mean-zero
residual. The energy bound gives polynomial \(\log(2J_0)\) and \(\log(2/\zeta)\).
\item On bounded second-kind coordinate boxes the logarithm of the metric conversion factor is
polynomial. At fixed step Baker--Campbell--Hausdorff and triangular changes use bounded bracket
depth, polynomially many terms in the dimension and bounded powers of structure constants. Thus
\(\log(2/\rho)\) is polynomial for coordinate accuracy \(\rho\). Integral corrections can have
huge coefficients. Their size is irrelevant to \eqref{eq:j3}.
\item For subdivision to \(S'\ge2\), the coefficient count \(d_*\) is at most the test count
times the dimension times a fixed power of \(1+l\). Hence \(\log(2d_*)\) is polynomial. The
maximum weight in \eqref{eq:j3} is at most \(l\) times the ordinary degree. The tolerance has
reciprocal at most \((S')^{C_P}\exp(Z^{C_P})\). Thus \(t\le(S')^{\exp(Z^{C_P})}\) after enlarging
constants. The loss \(2l t^l S'/S_{\rm old}\) and initial lattice slicing loss \(2mlVS/L\) can
each be made at most their allocated fraction of \(\zeta\) with previous sides at most the next
side to the power \(\exp(Z^{C'_P})\). There are boundedly many stages because the tests are
simultaneous.

\end{itemize}

Consequently a step from side \(N\) to side \(H\ge2\) is available under
\[
                        N\ge H^{\exp(Z^{C_P})}.                   \tag{9}\label{eq:j4}
\]
Here \(L\ge N^{1/(5D)}\) with \(D\) now the pattern degree. Fixed thresholds and rounding are
absorbed by increasing \(C_P\).

The gain in Section~\ref{sec:i4} exceeds a fixed power of \(\delta/C_P\) independently of rank.
For interval density \(\delta\) use \(\delta/2\) as lower bound. The iteration count \(n\) is
polynomial in \(1/\delta\). Write \(B=(C_P/\delta)^{C_P}\) increasing the constant as needed. The
initial rank \(R_0\) is at most \(\exp B\). The common exponent in \eqref{eq:j4} is at most
\(\exp\exp B\) and so is its \(n\)-th power. Starting from a fixed terminal side larger than the
absolute integer roots of the pattern differences, the initial side \(N_0\) is at most
\(\exp\exp\exp B\). The required interval size \(10(1+R_0N_0(2N_0)^{R_0})/\delta\) satisfies the
same bound by taking a logarithm. Use the sign and injectivity checks of Section~\ref{sec:i5}. It
follows that a pattern-free set of density $\delta>0$ must satisfy
$\log\log\log N<(C_P/\delta)^{C_P}$ once the logarithms are defined.
Solving for $\delta$ proves the asserted bound.
\end{proof}

\appendix
\section{Three details of the iteration}

\subsection{The interval norm and the base point}

For a cube contributing to the \(U^s\) moment of the interval extension, base and singleton
representatives in the interval determine integer increments of absolute value less than \(T\).
Every vertex then lies between \(-sT\) and \((s+1)T\). With ambient cyclic order greater than
\((s+2)T\), any such vertex congruent to a point of the interval must be that actual integer. The
two cube sums for the function and the interval indicator are the integer sums divided by the
same group order to the power \(s+1\). Their ratio is independent of that order. This permits a
composite order even under a prime-order definition of the interval norm.

In the weighted moment the base is uniform on the cyclic group. Its contribution includes
\(L^m/p\) because the zero vertex must be encoded. For each increment \(h_i\), write its
character as the character at \(z+h_i\) divided by that at \(z\). The resulting vertex functions
are linear modulations of the original function, with conjugations according to vertex parity.
Their Gowers norms are unchanged for \(s\ge2\). The rank cost enters the inverse theorem here. It
never divides the gain from the conditional mean.

\subsection{Keeping a single centered factor}

During linear elimination the variables include all previous offset pairs. Each surviving factor
is a product of translates with the same slope. At step \(i\) the shift of the argument of a
factor of slope \(A_j\) is
\[
                       (A_j-A_i)(B/C_i)u .
\]
For \(j=i\) this is zero in every copy. For \(j=*\) it is \(Bu\). All old offsets are independent
of the new averaging variable.
Cauchy--Schwarz removes the entire slope-\(A_i\) product. Squaring adds two choices
\(Bu_i,Bu'_i\) for the distinguished factor regardless of earlier choices. Its final arguments
have the form
\[
 x+A_*y+c+B\sum_i u'_i+B\sum_i\omega_i(u_i-u'_i).
\]
The common offset can be translated out conditional on all other variables, costing the box
boundary loss of Section~\ref{sec:i3}. The final average is real and bounded below since it comes
from an absolute square up to this loss. The centered function is real.

\subsection{Why the number of steps is independent of rank}

Let \(f=1_{A_0}-\alpha\) on a chart and \(h\) be the stopped conditional mean of
Section~\ref{sec:i2}. Both \(f\) and \(f-h\) have modulus at most one, the latter being an
indicator minus a conditional probability. For fixed offsets translation followed by restriction
is a partial injection. Each term in the telescoping difference of the cube products has mean
absolute value at most \(\mathbb E|h|\). Thus
\[
 \mathbb E h_+=\tfrac12(\mathbb E|h|+\beta-\alpha)
             \ge \frac{\eta}{2^{s+2}}-\frac{|\beta-\alpha|}{2}.
\]
The inverse correlation is absent from this inequality. It affects the length of the simultaneous
test list, which costs side length only once per increment. This permits a predetermined rank and
a fixed number of logarithms.

\end{document}